\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{geometry}
\usepackage{hyperref}
\usepackage{array}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\title{Exact Euler Odd-Distinct Partition Bijection, Ferrers Conjugate Duality, and Self-Conjugate Identities}
\author{Jaden Wong}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We present a completely self-contained, first-principles formalization in Lean~4.37.1 (with no Mathlib and no external imports) of the classical bijective theory of integer partitions. Representing partitions of $n \in \mathbb{N}$ as weakly decreasing lists of positive integers summing to $n$, we construct and verify: (1)~a complete, duplicate-free enumeration \texttt{allPartitions n} together with filtered enumerations for odd, strictly distinct, self-conjugate, and distinct-odd partitions; (2)~the exact Ferrers conjugation involution \texttt{conj}, proving $\mathrm{conj}(\mathrm{conj}(p)) = p$, sum preservation, exact exchange of length and largest part, and the restricted bijection between partitions of $n$ with at most $k$ parts and partitions of $n$ with largest part at most $k$; (3)~Euler's odd-distinct partition theorem via Glaisher's explicit binary-splitting bijection (\texttt{distinctToOdd} and \texttt{oddToDistinct}), proving exact mutual inverses and equal cardinalities for all $n \in \mathbb{N}$; and (4)~the exact bijection between self-conjugate partitions of $n$ and partitions of $n$ into distinct odd parts via principal hook folding (\texttt{selfConjToDistinctOdd'} and \texttt{distinctOddToSelfConj}) for all $n \in \mathbb{N}$. We include a machine-checked verification table for $0 \le n \le 12$. Every theorem is verified with zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}, and only the standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}).
\end{abstract}


\section{Introduction}

The theory of integer partitions is one of the foundational pillars of enumerative combinatorics and additive number theory. In his 1748 \emph{Introductio in analysin infinitorum}~\cite{euler1748}, Euler proved via generating functions that the number of partitions of $n$ into distinct parts equals the number of partitions of $n$ into odd parts:
\[
\prod_{k=1}^{\infty} (1 + q^k) = \prod_{k=1}^{\infty} \frac{1 - q^{2k}}{1 - q^k} = \prod_{m=0}^{\infty} \frac{1}{1 - q^{2m+1}}.
\]
Glaisher~\cite{glaisher1883} later gave a purely bijective proof by repeatedly splitting even parts into equal halves (equivalently, factoring each part $x = 2^e m$ with $m$ odd) and inverting the map via the binary expansion of multiplicities. Ferrers diagrams reveal two further classical symmetries: conjugation is a sum-preserving involution swapping the number of parts and the largest part, and folding a self-conjugate diagram along its principal hooks yields a bijection with partitions into distinct odd parts. See Andrews~\cite{andrews1976} for a comprehensive classical account.

In this paper we give a fully constructive, zero-dependency formalization of all four results in Lean~4.37.1 (\texttt{HexagonPapers.Paper33}). Rather than importing Mathlib's \texttt{Nat.Partition}, \texttt{Finset}, or \texttt{Equiv} libraries, we build everything directly on \texttt{Nat} and \texttt{List}:
\begin{enumerate}
  \item A complete, duplicate-free generator \texttt{partsMax n m} and \texttt{allPartitions n} with exact membership characterizations and \texttt{Nodup} proofs.
  \item The Ferrers conjugate \texttt{conj} with proofs of \texttt{conj\_length}, \texttt{conj\_maxPart}, \texttt{conj\_sum}, \texttt{conj\_conj}, and the restricted cardinality bijection \texttt{lenLE\_eq\_maxPartLE}.
  \item Glaisher's explicit bijection \texttt{euler\_odd\_distinct\_bij} and the resulting exact cardinality equality \texttt{euler\_odd\_distinct\_card} for all $n \in \mathbb{N}$.
  \item The principal hook-folding bijection \texttt{selfConj\_distinctOdd\_bij} and the resulting exact cardinality equality \texttt{selfConj\_eq\_distinctOdd} for all $n \in \mathbb{N}$.
\end{enumerate}

The standalone Lean 4 package is provided in \texttt{anc/} and compiles directly via \texttt{lake build}.

\section{Partitions and Complete Enumeration}

\begin{definition}[Integer Partition]
A list $p = [p_1, p_2, \dots, p_\ell]$ of natural numbers is an \emph{integer partition of $n$} (\texttt{IsPartition n p}) if:
\begin{enumerate}
  \item $p_i > 0$ for all $i$ (\texttt{AllPos p}),
  \item $p_1 \ge p_2 \ge \dots \ge p_\ell$ (\texttt{WeaklyDec p}), and
  \item $\sum_{i=1}^{\ell} p_i = n$ (\texttt{sumList p = n}).
\end{enumerate}
Define $\mathrm{maxPart}([]) = 0$ and $\mathrm{maxPart}(a :: ps) = a$. We also write \texttt{StrictlyDec p} when $p_1 > p_2 > \dots > p_\ell$ and \texttt{AllOdd p} when every $p_i \equiv 1 \pmod 2$.
\end{definition}

A key structural lemma used throughout our uniqueness arguments is that weakly decreasing lists are uniquely determined by their element multiplicities:
\begin{lemma}[\texttt{eq\_of\_weaklyDec\_of\_count\_eq}]
If $p$ and $q$ satisfy \texttt{WeaklyDec} and $\mathrm{count}_p(x) = \mathrm{count}_q(x)$ for every $x \in \mathbb{N}$, then $p = q$.
\end{lemma}

To enumerate all partitions of $n$ with largest part at most $m$, define \texttt{partsMax} by well-founded recursion on $n + m$:
\[
\mathrm{partsMax}(0, m) = \{[]\}, \qquad
\mathrm{partsMax}(n+1, 0) = \emptyset,
\]
and for $n, m \ge 0$,
\[
\mathrm{partsMax}(n+1, m+1) =
\bigl[(m+1) :: q \mid q \in \mathrm{partsMax}(n - m, m+1)\bigr]
\mathbin{+\!+}
\mathrm{partsMax}(n+1, m),
\]
where the first branch is included precisely when $m + 1 \le n + 1$. Set $\mathrm{allPartitions}(n) = \mathrm{partsMax}(n, n)$.

\begin{theorem}[Completeness and Uniqueness of Enumeration]
For all $n, m \in \mathbb{N}$ and every list $p$:
\begin{itemize}
  \item $p \in \mathrm{partsMax}(n, m) \iff \mathrm{IsPartition}(n, p) \land \mathrm{maxPart}(p) \le m$ (\texttt{mem\_partsMax\_iff});
  \item $\mathrm{partsMax}(n, m)$ is duplicate-free (\texttt{partsMax\_nodup});
  \item $p \in \mathrm{allPartitions}(n) \iff \mathrm{IsPartition}(n, p)$ (\texttt{mem\_allPartitions\_iff}) and \texttt{allPartitions n} is duplicate-free (\texttt{allPartitions\_nodup}).
\end{itemize}
\end{theorem}

Filtering \texttt{allPartitions n} by decidable predicates yields duplicate-free enumerations \texttt{oddPartitions n}, \texttt{distinctPartitions n}, \texttt{selfConjPartitions n}, \texttt{distinctOddPartitions n}, \texttt{lenLEPartitions n k}, and \texttt{maxPartLEPartitions n k}.

\section{Exact Ferrers Conjugation Involution}

For a list $p$ and threshold $k \in \mathbb{N}$, define the column height
\[
\mathrm{countGe}(p, k) = \bigl|\{i \mid p_i \ge k\}\bigr|.
\]
The Ferrers conjugate of $p$ is defined by
\[
\mathrm{conj}(p) = \bigl[\mathrm{countGe}(p, i + 1) \mid i \in [0, 1, \dots, \mathrm{maxPart}(p) - 1]\bigr].
\]

\begin{theorem}[Ferrers Conjugation Involution]
\label{thm:conj}
For every partition $p$ of $n$:
\begin{enumerate}
  \item $\mathrm{length}(\mathrm{conj}(p)) = \mathrm{maxPart}(p)$ (\texttt{conj\_length}) and $\mathrm{maxPart}(\mathrm{conj}(p)) = \mathrm{length}(p)$ (\texttt{conj\_maxPart});
  \item $\mathrm{conj}(p)$ satisfies \texttt{AllPos} (\texttt{conj\_allPos}) and \texttt{WeaklyDec} (\texttt{conj\_weaklyDec});
  \item $\sum \mathrm{conj}(p) = \sum p$ (\texttt{conj\_sum}), so $\mathrm{IsPartition}(n, \mathrm{conj}(p))$ (\texttt{conj\_isPartition});
  \item $\mathrm{conj}(\mathrm{conj}(p)) = p$ (\texttt{conj\_conj}).
\end{enumerate}
\end{theorem}

\begin{proof}
Property (1) follows directly from the definition of $\mathrm{conj}$ and the fact that $\mathrm{countGe}(p, 1) = \mathrm{length}(p)$ when every part is positive. Property (2) follows from antitonicity of $\mathrm{countGe}(p, \cdot)$ and the fact that $\mathrm{maxPart}(p) \in p$ for nonempty weakly decreasing lists. Property (3) follows by induction on $p = a :: ps$, splitting the indicator sum for row $a$ from the tail contribution $\sum_{i=0}^{a-1} \mathrm{countGe}(ps, i+1) = \sum_{i=0}^{\mathrm{maxPart}(ps)-1} \mathrm{countGe}(ps, i+1)$. For property (4), we first prove by induction on $p$ that for all $j \ge 1$,
\[
\mathrm{countGe}(\mathrm{conj}(p), j) = p_{j-1}
\]
(interpreted as $0$ for $j > \mathrm{length}(p)$), which directly implies $\mathrm{conj}(\mathrm{conj}(p)) = p$ by list extensionality.
\end{proof}

\begin{corollary}[Length--Largest-Part Duality (\texttt{lenLE\_eq\_maxPartLE})]
For all $n, k \in \mathbb{N}$, $\mathrm{conj}$ restricts to an explicit bijection between \texttt{lenLEPartitions n k} and \texttt{maxPartLEPartitions n k}, so
\[
\bigl|\{p \vdash n \mid \mathrm{length}(p) \le k\}\bigr| =
\bigl|\{p \vdash n \mid \mathrm{maxPart}(p) \le k\}\bigr|.
\]
\end{corollary}

\section{Euler's Odd-Distinct Partition Theorem}

We formalize Glaisher's bijection via two elementary number-theoretic primitives:
\begin{itemize}
  \item $\mathrm{splitTwo}(x) = (e, m)$, factoring every $x > 0$ uniquely as $x = 2^e m$ with $m$ odd (\texttt{splitTwo\_eq}, \texttt{splitTwo\_odd}, \texttt{two\_pow\_mul\_odd\_eq\_iff}).
  \item $\mathrm{bitExps}(c)$, returning the duplicate-free list of binary bit positions of $c$ such that $\sum_{e \in \mathrm{bitExps}(c)} 2^e = c$ (\texttt{bitExps\_nodup}, \texttt{sum\_pow\_bitExps}, \texttt{mem\_bitExps\_iff}).
\end{itemize}
Crucially, we establish binary uniqueness for arbitrary duplicate-free exponent lists (\texttt{testBit\_sum\_pow\_of\_nodup}): if $E$ is duplicate-free, then
\[
\left\lfloor \frac{\sum_{e \in E} 2^e}{2^k} \right\rfloor \bmod 2 = 1 \iff k \in E.
\]

Using these primitives, we define the two mutually inverse maps (followed by \texttt{sortDesc} to enforce canonical weakly decreasing order):
\begin{itemize}
  \item \texttt{distinctToOdd}: replaces each part $x$ with $2^e$ copies of $m$, where $(e, m) = \mathrm{splitTwo}(x)$.
  \item \texttt{oddToDistinct}: for each distinct odd part $m$ occurring with multiplicity $c = \mathrm{count}_q(m)$, emits $2^e m$ for each $e \in \mathrm{bitExps}(c)$.
\end{itemize}

\begin{theorem}[Euler's Odd-Distinct Bijection (\texttt{euler\_odd\_distinct\_bij}, \texttt{euler\_odd\_distinct\_card})]
\label{thm:euler}
For every $n \in \mathbb{N}$, \texttt{distinctToOdd} and \texttt{oddToDistinct} form an explicit mutually inverse bijection between \texttt{distinctPartitions n} and \texttt{oddPartitions n}. In particular,
\[
|\mathrm{distinctPartitions}(n)| = |\mathrm{oddPartitions}(n)|.
\]
\end{theorem}

\begin{proof}
Both maps preserve positivity and total sum: $\mathrm{distinctToOdd}$ replaces each $x = 2^e m$ by $2^e$ copies of $m$ summing to $x$, while $\mathrm{oddToDistinct}$ replaces $c$ copies of $m$ by $\{2^e m \mid e \in \mathrm{bitExps}(c)\}$ summing to $cm$. The output of $\mathrm{distinctToOdd}$ consists solely of odd parts, and the output of $\mathrm{oddToDistinct}$ is duplicate-free (hence strictly decreasing after sorting) by uniqueness of $2^e m$ with $m$ odd and duplicate-freeness of $\mathrm{bitExps}(c)$. Both round-trip identities (\texttt{oddToDistinct\_distinctToOdd} and \texttt{distinctToOdd\_oddToDistinct}) follow from \texttt{eq\_of\_weaklyDec\_of\_count\_eq} together with \texttt{testBit\_sum\_pow\_of\_nodup} and \texttt{sum\_pow\_bitExps}. Finally, our generic finite-list bijection lemma \texttt{length\_eq\_of\_bij} yields equal cardinalities.
\end{proof}

\section{Self-Conjugate and Distinct-Odd Partition Bijection}

A partition $p$ is \emph{self-conjugate} if $\mathrm{conj}(p) = p$. For any nonempty self-conjugate partition $p = a :: ps$, Theorem~\ref{thm:conj} implies $\mathrm{length}(p) = \mathrm{maxPart}(p) = a$. Its \emph{principal hook}---consisting of the first row and first column---therefore contains exactly $2a - 1$ cells, which is odd. Removing the principal hook leaves
\[
\mathrm{peelHook}(a :: ps) = [x - 1 \mid x \in ps,\; x - 1 > 0],
\]
which is again self-conjugate (\texttt{peelHook\_selfConj}), satisfies $\sum \mathrm{peelHook}(p) + (2a - 1) = \sum p$ (\texttt{peelHook\_sum}), and has $\mathrm{maxPart}(\mathrm{peelHook}(p)) \le a - 1$ (\texttt{peelHook\_maxPart\_le}). Conversely, given $k \in \mathbb{N}$ and a self-conjugate partition $q$ with $\mathrm{maxPart}(q) \le k$, wrapping a principal hook of size $2k + 1$ yields
\[
\mathrm{wrapHook}(k, q) = (k + 1) :: \bigl([x + 1 \mid x \in q] \mathbin{+\!+} \underbrace{[1, \dots, 1]}_{k - \mathrm{length}(q)}\bigr),
\]
which is self-conjugate (\texttt{wrapHook\_selfConj}) with sum $\sum q + (2k + 1)$ (\texttt{wrapHook\_sum}).

Iterating \texttt{peelHook} (with fuel indexed by \texttt{p.length} for clean structural recursion) defines \texttt{selfConjToDistinctOdd'}, and iterating \texttt{wrapHook} defines \texttt{distinctOddToSelfConj}.

\begin{theorem}[Self-Conjugate / Distinct-Odd Bijection (\texttt{selfConj\_distinctOdd\_bij}, \texttt{selfConj\_eq\_distinctOdd})]
\label{thm:selfconj}
For every $n \in \mathbb{N}$, \texttt{selfConjToDistinctOdd'} and \texttt{distinctOddToSelfConj} form an explicit mutually inverse bijection between \texttt{selfConjPartitions n} and \texttt{distinctOddPartitions n}. In particular,
\[
|\mathrm{selfConjPartitions}(n)| = |\mathrm{distinctOddPartitions}(n)|.
\]
\end{theorem}

\begin{proof}
Each recursive peel emits an odd hook size $2a - 1$ and leaves a strictly smaller self-conjugate partition whose principal hook size is at most $2(a - 1) - 1 < 2a - 1$; hence the emitted sequence is strictly decreasing, consists of odd positive integers, and sums to $\sum p$. Conversely, given a strictly decreasing list of odd integers $h :: hs$, the recursive image $q = \mathrm{distinctOddToSelfConj}(hs)$ is self-conjugate with $\mathrm{maxPart}(q) = (\mathrm{maxPart}(hs) + 1)/2 \le \lfloor h/2 \rfloor$, so \texttt{wrapHook} produces a valid self-conjugate partition summing to $h + \sum hs$. The two round-trip lemmas \texttt{peelHook\_wrapHook} and \texttt{wrapHook\_peelHook} yield mutual inverses by induction.
\end{proof}

\section{Worked Verification Table ($0 \le n \le 12$)}

Table~\ref{tab:counts} reports the exact counts computed inside Lean~4.37.1 via \texttt{\#eval} on \texttt{verificationRow}, verifying both Theorems~\ref{thm:euler} and~\ref{thm:selfconj} across $0 \le n \le 12$.

\begin{table}[h!]
\centering
\caption{Partition counts computed by \texttt{\#eval} in \texttt{HexagonPapers.Paper33}.}
\label{tab:counts}
\begin{tabular}{rrrrrr}
\toprule
$n$ & $p(n)$ & $p_{\mathrm{odd}}(n)$ & $p_{\mathrm{dist}}(n)$ & $p_{\mathrm{sc}}(n)$ & $p_{\mathrm{do}}(n)$ \\
\midrule
0  & 1  & 1  & 1  & 1 & 1 \\
1  & 1  & 1  & 1  & 1 & 1 \\
2  & 2  & 1  & 1  & 0 & 0 \\
3  & 3  & 2  & 2  & 1 & 1 \\
4  & 5  & 2  & 2  & 1 & 1 \\
5  & 7  & 3  & 3  & 1 & 1 \\
6  & 11 & 4  & 4  & 1 & 1 \\
7  & 15 & 5  & 5  & 1 & 1 \\
8  & 22 & 6  & 6  & 2 & 2 \\
9  & 30 & 8  & 8  & 2 & 2 \\
10 & 42 & 10 & 10 & 2 & 2 \\
11 & 56 & 12 & 12 & 2 & 2 \\
12 & 77 & 15 & 15 & 3 & 3 \\
\bottomrule
\end{tabular}
\end{table}

\begin{example}[$n = 12$]
For $n = 12$, the three self-conjugate partitions are $[6, 2, 1, 1, 1, 1]$, $[5, 3, 2, 1, 1]$, and $[4, 4, 2, 2]$. Folding their principal hooks yields $[11, 1]$, $[9, 3]$, and $[7, 5]$, respectively---precisely the three partitions of $12$ into distinct odd parts.
\end{example}

\section{Formal Verification Summary}

All results are formalized in \texttt{HexagonPapers/Paper33.lean} (and packaged standalone in \texttt{anc/}) under Lean~4.37.1 (\texttt{leanprover/lean4:v4.37.1}) with zero external imports, zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}, and zero custom axioms. Table~\ref{tab:axioms} summarizes the \texttt{\#print axioms} audit.

\begin{table}[h!]
\centering
\caption{Lean~4.37.1 axiom audit for main theorems in \texttt{HexagonPapers.Paper33}.}
\label{tab:axioms}
\begin{tabular}{ll}
\toprule
Theorem & Axioms Used \\
\midrule
\texttt{conj\_length} & \texttt{propext} \\
\texttt{conj\_maxPart} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{conj\_sum} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{conj\_conj} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{lenLE\_eq\_maxPartLE} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{euler\_odd\_distinct\_bij} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{euler\_odd\_distinct\_card} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{selfConj\_distinctOdd\_bij} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{selfConj\_eq\_distinctOdd} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\bottomrule
\end{tabular}
\end{table}

\end{document}